\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Endpoint cones and the helix]{Endpoint cones and a $C^1$ volume bound\\ for perturbations inside a helix}
\begin{abstract}
Among spatial curves agreeing with a one-turn helix on fixed
end arcs, we prove a strict local maximum of hull volume
divided by cubed length in the $C^1$ topology, modulo
reparametrization. We give a quadratic deficit in axial
coordinates. To estimate the extra volume due to loss of
convexity we project from both endpoints and bound the area
between a planar graph and its convex envelope. The resulting
cost uses at most three quarters of the quadratic length
penalty on the part of the perturbation that converges
weakly to zero.
\end{abstract}
\maketitle

\section{Statement}
Set $T=2\pi$, $b=1/\sqrt2$,
$P(t)=(\cos t-1,\sin t)$, and $r(t)=(P(t),bt)$ on $[0,T]$.
For a curve $\gamma$ write $V$ for its hull volume and $L$
for its length, with subscript zero for $r$. Then
$6V_0=bT^2$ and $L_0=T\sqrt{3/2}$. The unrestricted
fixed length problem appears in \cite[II.4]{K}. The local
bound in \cite{L} uses a Lipschitz estimate on the tangent
error. The absolute determinant method behind that estimate
can fail for rapidly oscillating perturbations \cite{O}.
Here we work directly with convex hulls.

\begin{theorem}\label{main}
Fix $0<\sigma<T/2$. There exist $c,\delta>0$ depending
only on $\sigma$ such that for
\[
        \gamma(t)=(P(t)+f(t),bt),\qquad \|f\|_{C^1}<\delta,
        \quad f=0\text{ on }[0,\sigma]\cup[T-\sigma,T],
\]
one has
\[
        6V_0(L/L_0)^3-6V\ge c\int_0^T |f'|^2 .
\]
\end{theorem}
A sufficiently $C^1$-close curve agreeing with $r$ near
both ends has increasing height and admits this axial
parametrization. The theorem imposes no bound on the second
derivative but keeps the two end arcs fixed.

\section{Two planar projections}
Use $X=P+f$ and let $\theta(t)$ be its planar polar angle,
continued from $\pi/2$ to $3\pi/2$. It is strictly increasing
for small perturbations since the reference angle has
derivative $1/2$ and both ends are fixed. Put
\[
 \ell_0(t)=t,\quad\ell_1(t)=T-t,\qquad q_e=X/\ell_e
                 \quad(e=0,1).
\]
Take limits at removable ends. Denote by $R_e(\theta)$
the radial function of the planar convex hull of $q_e$
including zero. At height $bh$ the horizontal section of
the spatial hull lies in both planar hulls scaled respectively
by $h$ and $T-h$. This follows by taking convex combinations,
since $X=\ell_e q_e$ and $\ell_e$ is affine.

For direction $\theta(t)$ integrate the first radial bound
up to height $bt$ and the second above it. The resulting
volume estimate is
\begin{equation}\label{bound}
    6V\le bT\int_0^T\det(X,X')\,dt+
    b\sum_e\int \ell_e^3
           \left(R_e^2-|q_e|^2\right)\,d\theta .
\end{equation}
Indeed the uncorrected radial terms sum to
$T|X|^2\,d\theta$. Each correction divided by $2b$
including its prefactor is the weighted planar area between
the projected trace and its convex hull. On a fixed ray
the weight is $\ell_e(t)^3$.

Write $q=P/\ell_e$ for a reference projection. Directly,
\[
   \det(q',q'')=(\ell_e-\ell_e'\sin t)/\ell_e^3>0
                    \qquad(0<t<T).
\]
The trace closes by a vertical segment and bounds a convex
set. To see this for $e=0$, the tangent turns strictly
from pointing left at zero to pointing up at $T$ through
the lower half-plane. There is no extra revolution because
the tangent makes angle strictly between zero and $\pi$
with the increasing radial vector. The vertical closing
segment continues upward to the initial point. The other
case follows by reflection and reversal. Each interior
trace point has a unique supporting contact. Thus the
corrections vanish for $f=0$. The radial sections used
in the estimate are then attained by segments from the
endpoints to the trace and the vertical chord, giving
the stated reference volume.

\section{The cost of bridging a planar graph}
Suppose $g$ lies above its endpoint chord $l$ on an
interval $J$, and $g_*$ is a smooth comparison graph with
$g_*''\ge k>0$. Put $z=g-l$. Integration by parts gives
\[
   k\int_J z\le-\int_J z'g_*'
       =\int_J z'(g'-g_*')-\int_J(z')^2
       \le\frac14\int_J(g'-g_*')^2 .
\]
We used $\int_J z'=0$. In particular the comparison graph
need not match the endpoint data.

We apply this to an arbitrary sequence $f_j\to0$ in $C^1$
under the hypotheses of Theorem~\ref{main}, with
$\eta_j=\|f_j'\|_2>0$. Write $F_j=f_j/\eta_j$.
After passing to a subsequence, $F_j$ tends uniformly and
weakly in $H^1$ to $F$, by the fixed zero boundary values
and the Cauchy--Schwarz modulus of continuity.
Write $U=P'$, $W=P''$, an oriented orthonormal frame.
For each endpoint the correction in \eqref{bound}, including
$b$, is bounded above by
\begin{equation}\label{estimate}
 \frac{b\eta_j^2}2\int_0^T
          \frac{\ell_e\,\det(q',F_j'-F')^2}
               {\det(q',q'')}\,dt +o(\eta_j^2).
\end{equation}

Here are details of the passage to graphs. The closed planar
region swept from zero to the projected trace has boundary
the trace and closing segment. Its convex hull replaces
open parts of that boundary by supporting chords. Indeed
on every ray of positive correction the outer point lies
inside a straight face with endpoints on the original
boundary. Consecutive contacts along that face delimit
the open intervals of correction, by the strict polar
order. These intervals all lie in
$[\sigma/2,T-\sigma/2]$ for large $j$, and their maximum
parameter length tends to zero. To verify this, an interval
must meet the perturbed central part, since a chord between
unchanged points of the convex reference region cannot
bulge beyond its trace. A sequence of long intervals would
limit to a supporting chord with distinct endpoints by
compactness of unit normals. The only such reference face
is the closing segment. Its outward normal points right,
so it cannot provide outer radial points in directions
through the central part, which have negative first
coordinate. In particular a face on the closing line cannot
cause a central correction. This proves both assertions.

On each such short arc use the reference unit tangent at
its left end for the horizontal coordinate $x$, and the left
normal for the vertical coordinate. The trace is a graph
$g$ above its supporting chord. As comparison take the graph
$g_*$ of $q+\eta_j G/\ell_e$, where $G$ is fixed, smooth
and zero near the ends. Use a slightly larger chart to
cover the graph interval. On the compact central range the
reference speed is bounded below, and the comparison second
derivative is uniformly
\[
            \det(q',q'')/|q'|^3+o(1)
\]
at the corresponding parameter, as the chart widths shrink.
Thus its infimum on each interval may replace that quantity
with uniform $o(1)$ error. The same uniform freezing applies
to the area weight $\ell_e^3$ and to $dx/dt=|q'|+o(1)$.

More explicitly, if $\xi$ is the parameter on the comparison
graph at the same horizontal coordinate as $t$, then
$|\xi-t|\le C\eta_j\|F_j-G\|_\infty$. Subtract the two
slopes first at equal parameter, using the quotient of
vertical and horizontal derivatives, and then move the
comparison parameter to $\xi$. This gives
\[
 \frac{g'-g_*'}{\eta_j}
    =\frac{\det(q',F_j'-G')}{\ell_e|q'|^2}+\mathcal E_j ,
 \qquad
 \|\mathcal E_j\|_2\le C\|F_j-G\|_\infty+o(1)
\]
on the union of disjoint parameter intervals. Indeed the
equal-parameter numerator uses $(F_j-G)'/\ell_e$ plus
a term bounded by $C\|F_j-G\|_\infty$. The horizontal
derivatives in the denominator converge uniformly to
$|q'|$, and the comparison slopes have bounded derivatives.
For each fixed $G$ the latter bounds eventually depend
only on the reference chart, since $\eta_j G\to0$ in $C^2$.

Apply the graph inequality, sum the weighted areas, and
extend the nonnegative slope bound to the central range.
The factors from the weight, curvature, horizontal measure
and slope square reduce to
$\ell_e/\det(q',q'')$. Approximate $F$ in $H^1$ and
uniformly by smooth $G$ supported inside the central range,
taking the limit in $j$ first. The triangle inequality for
the weighted $L^2$ norms removes the error above and proves
\eqref{estimate}.

For $f_*'=uU+vW$ the sum of the two integrands in
\eqref{estimate} with $f_*'=F_j'-F'$ is
\[
  \frac{(pv-cu)^2}{p}+\frac{(q_1v+cu)^2}{q_1}
       =T\left(v^2+\frac{c^2}{p q_1}u^2\right),
\]
where $p=t-\sin t$, $q_1=T-t+\sin t$, $c=1-\cos t$
(here $q_1$ denotes a scalar). The identity uses
$P=\sin t\,U-cW$. Now $p q_1\ge2c^2$. Indeed the
difference vanishes at zero, is symmetric about $\pi$
and has derivative $c(T-2t-2\sin t)\ge0$ on $[0,\pi]$.
Consequently the total correction is bounded by
\begin{equation}\label{saving}
   \frac34 bT\eta_j^2 A(F_j-F)+o(\eta_j^2),\qquad
   A(f_*)=\int_0^T(v^2+u^2/3).
\end{equation}

\section{The quadratic deficit}
For $f_*'=uU+vW$ put
\[
   Q(f_*)=A(f_*)-\int_0^T\det(f_*,f_*')
                         +\frac4{3T}\left(\int_0^T u\right)^2 .
\]
Taylor expansion at speed $\sqrt{3/2}$ gives
\[
 6V_0(L/L_0)^3-bT\int_0^T\det(P+f_j,P'+f_j')
                  =bT\eta_j^2 Q(F_j)+o(\eta_j^2).
\]
Indeed the speed change for $f'=uU+vW$ is
$(u+(v^2+u^2/3)/2)/\sqrt{3/2}+O(|f'|^3)$.
The linear change of the planar integral is
$2\int\det(f,U)=2\int u$, by integration by parts since
$U'=W$. Cubing the length gives the last term in $Q$.

Write $f_*=xU+yW$ with zero endpoint values. Then
$u=x'-y$, $v=y'+x$, and integration of $(xy)'$ gives
\[
 Q(f_*)=\int_0^T\left(y'^2-y^2+u^2/3\right)
                         +\frac4{3T}\left(\int_0^T y\right)^2.
\]
The periodic Wirtinger inequality gives nonnegativity,
with equality requiring $u=0$ and $y$ a first harmonic
of zero mean. When $f_*$ vanishes on the end arcs this
forces $y=0$ and then $x=0$.

By weak convergence and uniform convergence,
$Q(F_j)=Q(F)+A(F_j-F)+o(1)$. Combining with
\eqref{bound} and \eqref{saving}, the normalized deficit
after division by $bT\eta_j^2$ is bounded below by
\[
                      Q(F)+\tfrac14 A(F_j-F)+o(1).
\]
If the theorem failed one could take a sequence with
normalized deficit bounded above by $1/j$. This would
force $F=0$ and then $A(F_j)\to0$, contradicting
$\|F_j'\|_2=1$. This proves Theorem~\ref{main}.

The fixed arcs keep each bridge in a compact regular part
of the projections. The proof supplies no estimate uniform
as $\sigma\downarrow0$. The module \texttt{Item20ConeGap.lean}
checks the scalar graph inequality, combination of the cone
terms, rotating frame identity and deficit comparisons.
The geometric and functional analytic arguments are outside
Lean.

\end{document}